\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Which residents can a single invader displace?}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks[2]
\begin{document}
\title[Which residents can a single invader displace?]{Which residents can a single invader displace?}
\author{Deposited by Josh Winters}
\date{31 December 2026}
\begin{abstract}
Given a feeding map, two proposed equilibrium supports and one
entering species, can the specified residents disappear together?
Only the original residents and entrant are tested. Different target
sets may require different coefficients.
On a forest we prove a necessary and sufficient sign test. It
allows any designated consumers to require food, and fixes arbitrary
positive conversion ratios on the links if desired. The proof gives
rational realizations of every admissible target for rational ratios.
A tree calculation counts all possible targets in linearly many
arithmetic operations. On general diagonally stable networks with
unrestricted intrinsic growth, simultaneous losses are possible
exactly when one spanning tree gives the required signs to all of
them. The resulting decision problem is NP-complete even for
bipartite networks of maximum degree five without directed feeding cycles. The hardness
persists when every species of the original web has a private basal
food and every consumer requires prey.
\end{abstract}
\maketitle

\section{Which changes can one feeding map support?}

A predator arriving at a lake can reduce a grazer's abundance
and indirectly increase the abundance of its food. In a longer chain,
indirect effects can reach a species even when an intermediate one
disappears. Which directions are forced, and which groups can be lost
together? We ask about existence of a single transition when only
the signs and some biological restrictions are supplied.

Loop analysis relates the signs of paths and feedbacks to the
predictability of community responses \cite{DLR}.
Qualitative press perturbation analysis studies responses to sustained
changes, often through a community matrix inverse \cite{GA,Y}.
Invasion graphs compare equilibria with different sets of residents
\cite{HS,SS}. We use the latter setting. The change may be finite
and the balance equation of a resident can turn into a one-sided
inequality after its loss. The main issue is a converse. Do the
necessary path signs already suffice to produce every specified
combination of extinctions, with biologically restricted growth?

Let the feeding map be a finite simple graph with one direction
on each edge, pointing from the consumer to its prey. Consider
\[
 \dot x_i=x_i r_i(x),\qquad
 r_i(x)=b_i-d_i x_i+\sum_{j\sim i} A_{ij} x_j,\qquad d_i>0.
\]
Set $s_{ij}=\operatorname{sgn} A_{ij}$, equal to $+1$ if $i$ eats $j$
and $-1$ if $j$ eats $i$. Coefficients of nonedges and the diagonal
of $A$ are zero. Write $D=\operatorname{diag}(d_i)$. A community is
a nonnegative equilibrium, positive exactly on its support. A basal
species eats no species in the map. Designate any subset of consumers
as \emph{obligate}, requiring $b_i\le0$ at those vertices.
A support is \emph{fed} if every obligate member eats some member.

Fix a source $S$, an entrant $h\notin S$, losses $L\subseteq S$ and
target $T=(S\setminus L)\cup\{h\}$. A weak replacement consists of
communities $x,y$ with supports $S,T$ respectively and
$r_i(y)\le0$ for $i\in L$. A strict replacement requires $r_h(x)>0$
and $r_i(y)<0$ for all $i\in L$. Species missing twice undergo no
rate test. In both cases the two communities use the same coefficients.
Realizations for different target questions may use different
coefficients.

\section{The forest criterion}

In the subgraph induced by $S\cup\{h\}$ root the entrant's component
at $h$. Put $p_h=1$ and $p_i=s_{iu}p_u$ when $u$ is the parent of $i$.
Thus products are read as influences from the entrant outwards.
Give every other species label zero.

\begin{theorem}\label{forest}
On a forest every weak replacement satisfies
$\operatorname{sgn}(y_i-x_i)=p_i$ at every vertex.
The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item Some coefficients respecting the obligate growth constraints
admit the weak replacement.
\item $S,T$ are fed and $p_i=-1$ for every $i\in L$.
\item Some coefficients admit the strict replacement with negative
intrinsic growth at every designated consumer and positive intrinsic
growth at every basal species.
\end{enumerate}
In \textup{(iii)} one may additionally prescribe any positive ratio
$A_{ij}/(-A_{ji})$ for each link where $i$ eats $j$. Rational ratios
allow rational coefficients. The strict examples persist on relatively
open sets of parameters with the prescribed ratios.
\end{theorem}

\begin{proof}[Necessity and forced signs]
Write $\Delta=y-x$. At each changed resident $i$ some neighbour $j$
satisfies
\begin{equation}\label{trace}
 \operatorname{sgn}(A_{ij}\Delta_j)=\operatorname{sgn}\Delta_i.
\end{equation}
For a survivor subtract its balances. For a lost species the change
of its total input is at most $d_i\Delta_i<0$. Tracing such neighbours
cannot reverse an edge immediately, because $A_{ij}$ and $A_{ji}$
have opposite signs. On a forest this trace must reach $h$, the sole
changed vertex outside $S$. All vertices along the path change, with
signs as claimed.

The changed set is connected. An unchanged resident adjacent to it
would have exactly one changed neighbour, since two would give a
cycle. This contradicts unchanged balance. Therefore the whole
component changes. Finally an obligate consumer cannot balance at
positive abundance in the absence of food, since its damping cost is
strictly positive.
\end{proof}

\begin{proof}[Realization]
Assume \textup{(ii)} and let $n$ be the number of vertices.
We first choose all row magnitudes independently. Set
$x_h=0$, $x_i=1$ on $L$, and for all survivors in the rooted component
put
\[
 x_i=n+2+\#\{\text{steps towards prey}\}
          -\#\{\text{steps towards consumers}\}
\]
along the path from $h$ to $i$. The first count uses steps in the
direction of a feeding arrow. Thus a parent eating its child adds one,
and a child eating its parent subtracts one. Put $x_i=1$ on remaining residents
and zero elsewhere. Set $y=x+p$. Every survivor in the rooted
component starts above one. The two supports are exactly as required.

For a nonroot $i$ in the component give the parent $u$ magnitude one
in row $i$, and each child $j$ a positive magnitude $c_j$, with
$C=\sum_j c_j<1$. Then
\[
 \sum_j A_{ij}\Delta_j=p_i(1-C).
\]
Take $d_i=1-C$ for survivors and $0<d_i<1-C$ for losses.
Choose the intercept to balance at $x$. All survivors balance at
$y$ and all lost species have strictly negative rate there.

For an obligate $i$ we must arrange
\begin{equation}\label{margin}
 s_{iu}x_u+\sum_{j\ {\rm child}}s_{ij}c_jx_j-d_i x_i>0.
\end{equation}
The following limiting choices give a positive margin, hence rational
choices sufficiently close to them work.
\begin{itemize}[leftmargin=1.5em]
\item If $u$ is prey and $i$ leaves, send $C$ and $d_i$ to zero.
The limit is $x_u>0$, since $p_u=p_i=-1$ excludes $u=h$.
This covers simultaneous loss of the consumer and its only food.
\item If $u$ is prey and both survive, send $C$ to zero. The limit
is $x_u-x_i=1$. If $i$ survives but $u$ enters or leaves, the support
missing $u$ supplies another prey $j$ of $i$. It is a child.
Concentrate the child magnitudes at $j$, taking $c_j$ to one and
$C$ to one from below. The limit is $x_u+x_j>0$.
\item If $u$ eats $i$, a surviving prey child $j$ exists. For a
survivor $i$ use the target food test. For a loss use the source
test and $p_j=-p_i=1$. Concentrate the magnitudes at $j$ as above
and let $d_i$ tend to zero. The limit is $x_j-x_u>0$.
When $u$ survives, both steps on the path from $u$ to $j$ go
towards prey, giving a difference of two. Otherwise $x_u\le1$.
\end{itemize}
A basal resident automatically has positive intercept.

Balance $h$ at $y$ with any positive damping and edge magnitudes,
giving a prey present at $y$ sufficient weight if $h$ is obligate.
Its rate at $x$ is its damping plus the sum of magnitudes on its
child edges, hence positive. In each unchanged component balance the
residents at their common abundances, again weighting an occupied
prey sufficiently at each obligate species. Missing vertices have
free intercepts subject to the designated signs. Unused edge
magnitudes can be arbitrary positive numbers.

Finally multiply each complete growth equation by a positive scalar.
Choose one multiplier at a root in each tree. Along each successive
edge the ratio fixes a unique positive multiplier at the child.
These operations preserve both balances and strict signs. Rational
data suffice for rational ratios. The same scaling, chosen to equalize
magnitudes in the two directions, shows that a positive diagonal
multiple of $D-A$ has positive definite symmetric part. Hence every
principal block is invertible. Continuity of the support solutions
proves persistence under small perturbations.
\end{proof}

\begin{corollary}\label{count}
Without growth restrictions, if $k$ residents have negative labels there are
exactly $2^k$ possible targets, including no losses. With designated obligates the number
is computable in a linear number of arithmetic operations on integers
of at most $n+1$ bits.
\end{corollary}
\begin{proof}
Reject an unfed source. A negative label permits either membership
bit in the target, a positive one forces presence. Outside the
component the target is fixed. For each vertex count solutions
below it for each pair of bits specifying its own and its parent's
presence. Fix the bit of the vertex. Multiply over children the sums
of their two counts. If a present obligate lacks a present prey
parent, subtract the same product in which every prey child's bit
is fixed to zero. This removes exactly the unfed choices.
Inadmissible bits have count zero. Use the present root with a
missing parent. Each link is processed a bounded number of times.
\end{proof}

For fixed coefficients there is at most one target. Indeed both
candidate targets would be saturated on $S\cup\{h\}$, meaning all
missing species in that pool have nonpositive rates. With $H>0$
diagonal making the symmetric part of $H(D-A)$ positive definite,
two such states $y,z$ would give
$(y-z)^\top H(r(y)-r(z))\ge0$ by the missing-species tests, and
strict negativity by the matrix inequality if they differed.
Thus counting possible targets across parameters does not assert
that a sequence of such choices can coexist in one model.

The replacement has a dynamical interpretation. Restrict to this
pool, starting with all members present, for instance at $x$ with
a small positive introduction of $h$. The standard stability argument
\cite{Goh,TA} applies, also under the next section's hypothesis.
For abundances $z>0$ use
\[
 V(z)=\sum_i H_{ii}\bigl(z_i-y_i-y_i\log(z_i/y_i)\bigr),
\]
taking the summand at $y_i=0$ to be $H_{ii}z_i$. Then
\[
 \dot V=(z-y)^\top H r(y)-(z-y)^\top H(D-A)(z-y)
 \le -c\|z-y\|^2
\]
for some $c>0$, by saturation and diagonal stability. The sublevel
set bounds all coordinates above and keeps those with $y_i>0$
away from zero. The vector field is bounded there, so finite
integral of the squared distance implies convergence to $y$.

\section{Simultaneous losses when paths compete}

For a general feeding map require diagonal stability, namely a
positive diagonal $H$ such that $H(D-A)+(D-A)^\top H$ is positive
definite. This holds automatically for the forests above.
In fact every weak replacement already has strict entry. With
$\Delta=y-x\ne0$,
\[
 0<\Delta^\top H(D-A)\Delta=\Delta^\top H(r(x)-r(y))
 \le H_{hh}y_h r_h(x).
\]
Terms on survivors vanish and each leaver contributes a nonpositive
term. Thus only tied losses distinguish the two tests.
Let $U$ be the component of $h$ in $S\cup\{h\}$.

\begin{theorem}\label{general}
With unrestricted intrinsic growth and diagonal stability the
specified weak replacement is possible if and only if $L\subseteq U$
and some spanning tree of $U$, rooted at $h$, gives negative labels
to all vertices of $L$. In that case a strict replacement is possible.
One may prescribe any positive conversion ratios as in
Theorem~\ref{forest}.
\end{theorem}
\begin{proof}
Among changed vertices let $R$ consist of those reachable from $h$
by steps $j$ to $i$ satisfying \eqref{trace}. Suppose $W$ is the
nonempty set of remaining changed vertices. For each $i\in W$,
\[
 \Delta_i [(D-A)\Delta]_i\le0.
\]
The expression vanishes for a survivor and is nonpositive at a
loss. Every external term $\Delta_i A_{ij}\Delta_j$ with $j\notin W$
is nonpositive, since a positive term would extend reachability.
Consequently
\[
 \Delta_W^\top H_{WW}(D-A)_{WW}\Delta_W\le0,
\]
a contradiction. Choose a reaching tree by shortest directed
distances from $h$. Its labels agree with the actual signs.
Extend to a spanning tree of $U$ by attaching unchanged vertices.
Only the labels on the losses are required.

Conversely, extend the indicated tree to a spanning forest of the
full map. No edge inside $U$ is added since it would close a cycle.
The extension
does not connect $U$ to other occupied vertices within the induced
pool. Apply Theorem~\ref{forest} without growth restrictions.
Restore every omitted pair with sufficiently small positive
magnitudes and the prescribed ratio. Strict signs persist by
continuity, as does the strict matrix inequality with the same $H$.
\end{proof}

In particular a single resident can be lost precisely when a negative
simple influence path to it exists. Extend that path to a spanning
tree to see sufficiency. For several residents the paths must be
compatible. With vertices $h,t,f,v,a,b$ take the feeding links
\[
 t\to h,\quad v\to t,\quad f\to h,\quad f\to v,\quad
 v\to a,\quad b\to v .
\]
All but $h$ are residents. The path through $t$ gives $v$ a positive
label and permits loss of $a$. The path through $f$ gives $v$ a
negative label and permits loss of $b$. No tree permits both.

\section{The complexity of joint losses}

\begin{theorem}\label{hard}
The decision problem of Theorem~\ref{general} is NP-complete even
if the undirected map is bipartite, the feeding arrows form a directed
acyclic graph and all species but $h$ are in the source. This holds
also with unit conversion ratios, maximum degree five and diameter
$O(\log n)$. The analogous problem on such
maps with one private basal prey attached to every original vertex,
those prey present throughout and all consumers obligate, is
NP-complete as well, with degree bound six.
\end{theorem}
\begin{proof}
A spanning tree is a polynomial certificate in the unrestricted
problem. Reduce from satisfiability of formulas with clauses of
size at most three. We may require each clause to be all positive
or all negative. Replace a mixed clause $P\vee N$, split into its
positive and negative parts, by $P\vee z$ and $N\vee\neg z$ with
a fresh variable. Some choice of $z$ satisfies both exactly when
the original clause holds. Discard repeated literals and tautologies.

Bound occurrences by replacing each variable occurring $k\ge2$
times by $k$ copies, one per occurrence. Force the copies equal
by the cycle of implications $x_i\Rightarrow x_{i+1}$ with cyclic
indices. Split each mixed implication clause as above with its own
fresh variable. Every copy now occurs three times and each new
variable twice.

Grow a balanced binary tree from $h$ with one leaf per variable
(including all copies and fresh variables),
subdividing every edge once. For one variable the tree is just $h$.
Each child eats its parent. All leaves
have even depth. For each variable make vertices $t,f,v$ with
the four links of the preceding example using its assigned leaf
in place of $h$. Make a vertex for
each clause. In a positive clause $a$ use $v\to a$ for each
participating variable. In a negative clause $b$ use $b\to v$.
Require exactly the clause vertices to leave. The even-depth vertices
and all $v$ form one side of a bipartition. In a topological ordering
put $f$ and negative clauses first, followed by $v$, then $t$,
positive clauses and the binary tree from the leaves upwards.
Only the variable vertices can exceed degree three, with at most
five incident links. Every vertex is within $O(\log n)$ of $h$.

In a witnessing tree, read $v$ as true when its label is positive.
The parent of a clause must be a variable vertex. The clause's
negative label forces that variable to satisfy it. Even a variable
reached through a clause has just one label. Conversely
take the whole binary tree, which gives every leaf positive label.
Attach $t,f$ to their assigned leaf and $v$ to $t$ for true or $f$
for false.
Attach each clause to a satisfying variable. This gives the required
tree. Theorem~\ref{general} applies with unit ratios.

For the last assertion append a new leaf eaten only by each original
vertex $i$. The leaves are basal, and do not alter bipartiteness or
directed acyclicity. They cannot help a spanning tree reach any
original vertex. The necessity proof of Theorem~\ref{general}
holds at any intercepts and therefore still applies. To show
sufficiency start with a strict realization on the original vertices.
Give the new leaf damping $M$, intercept $MB$ and opposite unit
interactions, so its abundance is $B-x_i/M$. Decrease the damping
of $i$ by $1/M$ and its intercept by $B$. Substitution restores
every original rate. Choose $M$ large enough to preserve diagonal
stability of the original block with the same weights, then $B$
large enough for positive leaf abundances and negative consumer
intercepts. Give each leaf the same diagonal weight as its consumer,
so cross terms cancel. The extended matrix remains diagonally
stable. These arguments give a tree certificate also on this
specified family of instances.
\end{proof}

The private prey can be abundant enough to reproduce the freedom
of arbitrary intrinsic rates. This construction gives no hardness
result under a fixed upper bound on the available food supply.
The reduction uses an unbounded number of losses. It leaves open
the complexity even for one specified loss and does not characterize arbitrary
obligate feeding on general graphs. The certificate for the
private-prey family does not establish membership in NP for the
general obligate problem. The hardness result is
compatible with easy checks at fixed coefficients, and with the
linear tree calculation when there is only one path between any two
members of a component. The data required for a field prediction
remain substantial. In particular, observations made under changing
temperature, immigration or resource supply need not compare two
equilibria of the same model.

\section*{Research disclosure}
This work is entirely AI-generated. No human authorship or understanding is claimed.
Josh Winters accepts responsibility for the deposit. Claude Opus 5.6 and Gemini Carbon reviewed a later draft.

OpenAI Codex developed the mathematical arguments, implemented the
forest construction and prepared this manuscript. The results here
have analytic proofs. Claude Opus 5.6 and Fable 5.2 reviewed an earlier
draft. Fable suggested bounding the degree in the reduction.
No independent human review is claimed.

\end{document}